\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{enumitem}
\usepackage{tikz-cd}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{
  pdftitle={Smallness of dependent products and W-types can fail under exact completion},
  pdfauthor={Zhenyu Sun}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\E}{\mathcal E}
\newcommand{\Scl}{\mathcal S}
\newcommand{\F}{\overline{\mathcal E}}
\newcommand{\Tcl}{\overline{\mathcal S}}
\newcommand{\N}{\mathbb N}
\newcommand{\two}{\mathbf 2}
\newcommand{\one}{\mathbf 1}
\newcommand{\cov}{\twoheadrightarrow}
\newcommand{\sub}{\hookrightarrow}
\newcommand{\pair}[1]{\langle #1\rangle}
\newcommand{\rz}{\Vdash}
\newcommand{\ap}[2]{\varphi_{#1}(#2)}
\newcommand{\sz}{\sigma}
\newcommand{\PSm}{(\Pi\mathrm S)}
\newcommand{\WS}{(\mathrm{WS})}
\newcommand{\PE}{(\Pi\mathrm E)}
\newcommand{\WE}{(\mathrm{WE})}
\newcommand{\AMC}{(\mathrm{AMC})}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Dec}{\operatorname{Dec}}
\newcommand{\Set}{\mathbf{Set}}
\newcommand{\Sup}{\mathsf{sup}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\imply}{\Rightarrow}

\title{Smallness of dependent products and W-types\\can fail under exact completion}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Van den Berg and Moerdijk conjectured that exact completion can destroy the smallness of dependent products and of W-types. We prove both conjectures with a single example in ZFC. In the source category each assembly carries a distinguished subset. Maps with modest fibres form a representable class of small maps satisfying Collection, and all monomorphisms are small. In the exact completion every small object has at most countably many global elements. Yet a small quotient~$Q$ of~$\one+\one$ admits exactly one map from the natural numbers object~$N$ for each binary sequence. Hence~$Q^N$ is not small. Using these sequences as families of leaf labels gives uncountably many trees of height one for a small map with small codomain.

A second example gives both failures along a subterminal inclusion. For a family of assemblies graded by frames, we show that each smallness axiom survives exactly when the source satisfies the weak axiom of multiple choice.
\end{abstract}

\tableofcontents

\section{Introduction}

In algebraic set theory a quotient of a small object is small. Exact completion adjoins such quotients, which can then serve as targets of functions or as labels for leaves of well-founded trees. We ask whether the resulting function spaces and tree objects must still be small.

We follow van den Berg and Moerdijk~\cite{I} and write~$J:(\E,\Scl)\to(\F,\Tcl)$ for the relative exact completion. A cover is a regular epimorphism. A map is \emph{small} if it belongs to the specified class, and an object is small if its map to the terminal object~$\one$ is small. For a small map~$f:X\to A$, consider the dependent product and the associated polynomial
\begin{equation*}
 \Pi_f:\E/X\longrightarrow\E/A,\qquad
 P_f(Z)=\sum_{a:A}Z^{X_a}\,.
\end{equation*}
The existence axiom~$\PE$ asks that pullback along each such~$f$ have a right adjoint~$\Pi_f$. The stronger axiom~$\PSm$ requires this functor to preserve small \emph{arrows} in the slices. The axiom~$\WE$ asks for an initial~$P_f$-algebra~$W_f$ that remains initial after reindexing to every slice. The axiom~$\WS$ further requires~$W_f$ to be small whenever~$A$ is small.

For representable classes of small maps, the existence axioms are preserved under exact completion when both hold in the source. Van den Berg and Moerdijk conjectured that the two smallness axioms can fail~\cite[\S\S\,6.4--6.5]{I}. They later proved preservation of both under the weak axiom of multiple choice~\cite[Theorems~3.9 and~3.10]{AMC}. We give a single example in which both fail. We use \textup{(M)} for the axiom that all monomorphisms are small and write~$\Gamma=\Hom_{\F}(\one,-)$.

\begin{theorem}\label{thm:main}
In ZFC there is a positive Heyting category~$\E$ with a representable class~$\Scl$ of small maps satisfying \textup{(A1)--(A9)}, \textup{(M)},~$\PSm$ and~$\WS$ whose exact completion satisfies~$\PE$ and~$\WE$ but fails both~$\PSm$ and~$\WS$.

In one such example, every small object of~$\F$ has at most countably many global elements. The natural numbers object~$V$ is small, and there is a small quotient~$Q$ of~$\one+\one$ in~$\F$ with
\begin{equation*}
 \Gamma(Q^V)\cong\mathcal P(\N),\qquad
 Q^V\sub W_f,\qquad f:V\longrightarrow\one\xrightarrow{\iota_1}\one+Q\,,
\end{equation*}
where~$\iota_1$ is the first coproduct injection. In a second example the same conclusions hold with a small subterminal object~$V$ in place of the natural numbers object.
\end{theorem}

The first example uses assemblies, in which a program must track the action of a map on realizers. We also distinguish a subset of each assembly. A cover must lift realizers by a program and must also lift distinguished elements. The two lifts can differ. We exploit this by marking the graph of an arbitrary binary sequence while using the same program for all sequences. The quotient~$Q$ identifies the two bits over elements outside the distinguished subset. Composing the bit projection with the quotient map gives an arrow that descends along the cover to~$V\to Q$. Its values on global elements recover the sequence.

Theorem~\ref{thm:formula} computes maps to this quotient for assemblies graded by a frame. Section~\ref{sec:failure} uses the computation to prove Theorem~\ref{thm:main}, and Theorem~\ref{thm:iff} characterizes preservation within this family. Since the source already has a class of small maps, the examples also apply to display maps. All choices of representatives and programs are made in the external metatheory. Numbered references to results in the literature follow the arXiv versions listed below.

\section{Graded assemblies}\label{sec:assemblies}

An assembly assigns to each element a nonempty set of natural numbers that realize it. We give each element a second attribute, its grade. A map must respect both attributes, but the program that tracks the map has access only to realizers. The distinction matters most for covers.

Fix an acceptable enumeration~$(\varphi_e)_{e\in\N}$ of the unary partial recursive functions and a recursive coding of pairs and finite tuples with recursive projections. A requirement that~$\ap e n$ realize an element includes definedness. We use the parameter theorem and Kleene's recursion theorem for this enumeration. For the relation between assemblies and families of modest sets, see~\cite[Remark~6.9]{II}.

Let~$L$ be a set-sized frame with bottom~$d$, top~$\tau$ and Heyting implication~$\imply$. Thus finite meets distribute over arbitrary joins, and~$r\leq(u\imply v)$ if and only if~$r\wedge u\leq v$. We impose the following conditions on nonempty families in~$L$.
\begin{enumerate}[label=\textup{(G\arabic*)},leftmargin=*,itemsep=2pt]
\item Every nonempty family has a nonempty, at most countable subfamily with the same join.
\item Every nonempty family with join~$\tau$ has a member equal to~$\tau$.
\end{enumerate}
Both the one-element frame and the chain~$d<\tau$ satisfy these conditions.

\begin{definition}\label{def:graded}
An object~$X$ of~$\E_L$ consists of a set~$|X|$ and, for each~$x\in |X|$, a nonempty set~$\rho_X(x)\subseteq\N$ of realizers and a grade~$\sz_X(x)\in L$. Write~$n\rz_X x$ for~$n\in\rho_X(x)$. An arrow~$f:X\to Y$ is a function satisfying~$\sz_X(x)\leq\sz_Y(fx)$ for every~$x$ and admitting a \emph{tracker}, an index~$e$ such that
\begin{equation*}
  n\rz_X x \quad\Longrightarrow\quad \ap e n\rz_Y f(x)\,.
\end{equation*}
Arrows are equal when their underlying functions are equal. A map~$f:X\to A$ belongs to~$\Scl_L$ if it has \emph{modest fibres}, that is, if
\begin{equation}\label{eq:mod}
  fx=fx',\qquad n\rz_X x,\qquad n\rz_X x'
    \quad\Longrightarrow\quad x=x'\,.
\end{equation}
\end{definition}

We usually suppress the subscript~$L$. An object is \emph{modest} if distinct elements have disjoint sets of realizers. These are exactly the small objects of~$\E$. Each modest object has at most countably many elements, as one sees by taking the least realizer of each element.

For the two-element chain, a grading amounts to a distinguished subset~$X_*=\{x\in |X|:\sz_X(x)=\tau\}$. We call these objects \emph{marked assemblies}. An arrow must send marked elements to marked elements. An unmarked element still has realizers.

\subsection{Covers}

\begin{lemma}\label{lem:cov}
The category~$\E$ is regular and has disjoint, pullback-stable finite sums. Its monomorphisms are precisely the injections. A map~$p:Y\to X$ is a cover if and only if there is an index~$u$ such that
\begin{equation}\label{eq:lift}
 n\rz_X x \quad\Longrightarrow\quad
 \exists y\in p^{-1}(x)\ \ \ap u n\rz_Y y
\end{equation}
and, for every~$x\in |X|$,
\begin{equation}\label{eq:join}
 \sz_X(x)=\bigvee_{py=x}\sz_Y(y)\,.
\end{equation}
\end{lemma}

\begin{proof}
The terminal object is a singleton of grade~$\tau$ realized by~$0$. Pullbacks have the usual underlying sets, paired realizers and meets of grades. Equalizers inherit grades and realizers. Injections are monic, and constant maps from a singleton of grade~$d$ detect failure of injectivity. Sums are disjoint unions with tagged realizers and unchanged grades. Decoding tags gives the inverse to the canonical map from a sum of pullbacks to the pullback of a sum.

If both conditions hold,~$p$ is surjective by~\eqref{eq:lift}. Any arrow out of~$Y$ agreeing on the kernel pair of~$p$ descends uniquely as a function. Precomposing its tracker with~$u$ gives a tracker for this function, and~\eqref{eq:join} gives the grade inequality. Thus~$p$ is the coequalizer of its kernel pair.

For an arbitrary~$p$, give each~$x$ in its set-theoretic image the realizer set~$\bigcup_{py=x}\rho_Y(y)$ and the grade~$\bigvee_{py=x}\sz_Y(y)$. The map onto this image satisfies both conditions, using the identity program in~\eqref{eq:lift}. The inclusion into~$X$ is monic and is tracked by any tracker of~$p$. If~$p$ is a regular epimorphism, the inclusion is invertible. Its inverse supplies the program in~\eqref{eq:lift} and the reverse grade inequality in~\eqref{eq:join}.

Finally, pull a cover back along~$g:Z\to X$. From a realizer of~$z$ compute one of~$g(z)$, apply~$u$, and pair the result with the original realizer. The grade of~$z$ is recovered because
\begin{equation*}
 \bigvee_{py=gz}\bigl(\sz_Z(z)\wedge\sz_Y(y)\bigr)
   =\sz_Z(z)\wedge\sz_X(gz)=\sz_Z(z)\,.\qedhere
\end{equation*}
\end{proof}

In marked assemblies,~\eqref{eq:join} requires a surjection to map~$Y_*$ onto~$X_*$. The program in~\eqref{eq:lift} may nevertheless return a realizer of an unmarked lift of a marked element.

\subsection{Dependent products}

\begin{proposition}\label{prop:pi}
The category~$\E$ is locally cartesian closed and positive Heyting. Each~$\Pi_f$ preserves small arrows, so~$\Scl$ satisfies~$\PSm$.
\end{proposition}

\begin{proof}
Let~$g:Z\to X$ and write~$X_a=\{x\in |X|:fx=a\}$. An element of~$\Pi_f g$ over~$a$ is a section~$t:X_a\to |Z|$ of~$g$ on underlying sets for which a single program takes realizers of each~$x\in X_a$ to realizers of~$t(x)$. Give this element the realizers and grade
\begin{align}
 \pair{n,e}\rz(a,t)
 &\iff n\rz_A a\ \text{ and }\
   \forall x\in X_a\ \forall m\in\rho_X(x)\quad \ap e m\rz_Z t(x)\,,
    \label{eq:pi-real}\\
 \sz(a,t)&=\sz_A(a)\wedge
   \bigwedge_{x\in X_a}\bigl(\sz_X(x)\imply\sz_Z(t(x))\bigr)\,.
    \label{eq:pi-grade}
\end{align}
Evaluation applies~$e$ to the argument realizer. Conversely, by the parameter theorem, a tracker for~$T\times_A X\to Z$ over~$X$ specializes uniformly to any realizer of an element of~$T$. Pair the computed base realizer with the resulting index. For an element of~$T$ of grade~$r$ over~$a$, the inequality~$r\leq\sz(a,t)$ is equivalent to~$r\wedge\sz_X(x)\leq\sz_Z(t(x))$ for all~$x\in X_a$. These operations give the natural bijection for~$f^*\dashv\Pi_f$.

Finite joins of subobjects are images of copairings, stable by Lemma~\ref{lem:cov}. Each~$\Pi_f$ preserves terminal objects and monomorphisms, so it restricts to a right adjoint on subobjects.

For a small arrow~$h:Z\to Z'$ over~$X$, the map~$\Pi_f h$ sends~$(a,t)$ to~$(a,h\circ t)$. Suppose two sections have the same image and share~$\pair{n,e}$. At each~$x\in X_a$, applying~$e$ to a realizer of~$x$ gives a common realizer of their values. These have the same image under~$h$, so~\eqref{eq:mod} makes them equal. Thus the sections agree.
\end{proof}

\section{Small maps and well-founded trees}\label{sec:small}

\subsection{Collection and representation}

The two conditions for a cover play different roles in Collection. A list indexed by realizers provides a uniform lifting program. A second list recovers the grades. Condition~\textup{(G1)} ensures that this second list can also be indexed by natural numbers.

\begin{proposition}\label{prop:axioms}
The class~$\Scl$ satisfies \textup{(A1)--(A9)} of~\cite[Proposition~2.10]{I} and contains all monomorphisms. There is a small map~$\pi$ such that every small map is isomorphic to a pullback of~$\pi$.
\end{proposition}

\begin{proof}
Pullback stability (A1) follows by projecting a common paired realizer. For descent (A2), suppose a map becomes small after pullback along a cover of its base. Given two elements of the same fibre with a common realizer, choose one lift of their base point along the cover. Pair the common realizer with a realizer of this lift. Modesty in the pullback gives equality. Tags prove closure under sums (A3) and distinguish the elements of~$\one+\one$, giving finiteness (A4) together with the cases~$0\to\one$ and~$\one\to\one$.

For a composite of small maps, a tracker of the first sends a common realizer to a common realizer at the intermediate object. Apply~\eqref{eq:mod} first to the second map and then to the first to get (A5). For quotients (A6), suppose~$p:Y\cov X$ and~$fp$ is small. If~$fx=fx'$ and~$n$ realizes both~$x$ and~$x'$, then~$\ap u n$ in~\eqref{eq:lift} realizes lifts~$y,y'$ in a single fibre of~$fp$. Hence~$y=y'$ and~$x=x'$. Injections satisfy~\eqref{eq:mod}, proving (M). A subobject is bounded when its inclusion is small. Hence every subobject is bounded, so universal quantification preserves boundedness (A8). Every diagonal is small as well (A9).

\smallskip\noindent\emph{Collection (A7).}
Let~$p:Y\cov X$ be a cover and~$f:X\to A$ small. We construct~$v:Z\to Y$ such that~$pv$ is a cover and~$fpv$ is small. This gives a covering square over~$\id_A$, since the comparison map to~$A\times_A X$ is~$pv$.

Fix~$u$ as in~\eqref{eq:lift}. For each~$x\in |X|$ choose two lists in~$p^{-1}(x)$.
\begin{enumerate}[label=\textup{(\arabic*)},start=0,leftmargin=*,itemsep=2pt]
\item For each~$n\rz_X x$, choose~$y_{x,0,n}$ realized by~$\ap u n$.
\item By~\eqref{eq:join} and \textup{(G1)}, choose a sequence~$(y_{x,1,j})_{j\in\N}$ whose grades have join~$\sz_X(x)$, allowing repetitions.
\end{enumerate}
Take~$|Z|$ to be the triples~$(x,i,j)$ indexing the lists and put~$v(x,i,j)=y_{x,i,j}$. Give a triple the grade of its chosen lift and the realizer set
\begin{equation*}
 \rho_Z(x,i,j)=
 \bigl\{\pair{n,i,j,m}:n\rz_X x,\ m\rz_Y y_{x,i,j}\bigr\}\,.
\end{equation*}
Projection to~$m$ tracks~$v$. The program~$n\mapsto\pair{n,0,n,\ap u n}$ lifts realizers for~$pv$ without computing the chosen lists. The second list gives the required grade equality. If two triples over the same~$a$ share a realizer, their first coordinates agree by modesty of the fibre of~$f$, and the indices agree by decoding. Thus~$fpv$ is small.

\smallskip\noindent\emph{Representation.}
A code~$c=(\mathcal D,s)$ consists of a pairwise disjoint family~$\mathcal D$ of nonempty subsets of~$\N$ and a function~$s:\mathcal D\to L$. The empty family is allowed. These codes form a set, since each is determined by the graph of~$s$ in~$\mathcal P(\N)\times L$. Give every code grade~$\tau$ and sole realizer~$0$, obtaining an object~$U$. Define
\begin{equation*}
 \pi:\widetilde U\longrightarrow U,\qquad
 (c,D)\longmapsto c,\qquad D\in\mathcal D\,.
\end{equation*}
Give~$(c,D)$ grade~$s(D)$ and realizer set~$D$. The constant program with value~$0$ tracks~$\pi$, and disjointness gives smallness.

For a small map~$f:X\to A$, send~$a$ to~$(\mathcal D_a,s_a)$, where
\begin{equation*}
 \mathcal D_a=\{\rho_X(x):x\in X_a\},\qquad
 s_a(\rho_X(x))=\sz_X(x)\,.
\end{equation*}
Condition~\eqref{eq:mod} makes this a well-defined code. The resulting arrow~$A\to U$ is tracked by the constant~$0$. Under the identification of the pullback with pairs~$(a,D)$, the bijection~$x\mapsto(fx,\rho_X(x))$ preserves grades in both directions because~$\sz_X(x)\leq\sz_A(fx)$. A tracker pairs the output of a tracker for~$f$ with the input, and the inverse uses the second projection.
\end{proof}

\subsection{Indexed W-types}

At each node of a realized tree, a single program must realize the subtrees for all inputs in the branching fibre. This requirement lets us prove smallness by induction on trees, even when the branching map is arbitrary.

\begin{proposition}\label{prop:trees}
Every~$f:X\to A$ in~$\E$ has an indexed W-type. If~$A$ is small, then~$W_f$ is small.
\end{proposition}

\begin{proof}
Consider the set of well-founded trees with a label~$a\in |A|$ at each node and the outgoing edges at that node indexed by~$X_a$. Such trees form a set because one can encode them by partial labellings of finite strings in~$|X|$. For a tree~$w=\Sup_a(t)$ with immediate subtrees~$t(x)$, define recursively
\begin{align}
 \pair{n,e}\rz w
 &\iff n\rz_A a\ \text{ and }\
    \forall x\in X_a\ \forall m\in\rho_X(x)\quad \ap e m\rz t(x)\,,
    \label{eq:w-real}\\
 \sz(w)&=\sz_A(a)\wedge
    \bigwedge_{x\in X_a}\bigl(\sz_X(x)\imply\sz(t(x))\bigr)\,.
    \label{eq:w-grade}
\end{align}
Keep exactly the trees that have a realizer, obtaining~$W_f$. Each immediate subtree of a retained tree is retained, since every~$x$ has a realizer.

In~$P_f Z$ we may use pairs~$\pair{n,e}$ where~$n$ realizes the root label and~$e$ sends branch realizers to realizers in~$Z$. Indeed, for the section of~$X\times Z\to X$ in~\eqref{eq:pi-real}, a program can insert the branch realizer into the output pair or project it away. For the grade in~\eqref{eq:pi-grade}, use~$(u\imply(u\wedge v))=(u\imply v)$. Thus~\eqref{eq:w-real} and~\eqref{eq:w-grade} give an isomorphism~$\Sup:P_f W_f\to W_f$.

\smallskip\noindent\emph{Initiality.}
Let~$H$ track an algebra~$h:P_f Z\to Z$ in this convention. Write~$\simeq$ for equality of partial computations. By the parameter theorem there is a total recursive function~$s$ with~$\ap{s(k,e)}m\simeq\ap k{\ap e m}$. Kleene's recursion theorem gives an index~$k$ satisfying
\begin{equation*}
  \ap k{\pair{n,e}}\simeq\ap H{\pair{n,s(k,e)}}\,.
\end{equation*}
We define~$F:|W_f|\to |Z|$ by well-founded recursion, proving at each step that~$k$ tracks~$F$ and~$\sz(w)\leq\sz_Z(Fw)$. Suppose these assertions hold for the immediate subtrees of~$w=\Sup_a(t)$. For any~$\pair{n,e}\rz w$, the program~$s(k,e)$ tracks~$F\circ t$. Hence~$(a,F\circ t)$ belongs to~$P_f Z$, and we can set
\begin{equation*}
  F(w)=h(a,F\circ t)\,.
\end{equation*}
This value is independent of the chosen realizer. The computation on the right of the fixed point equation terminates and realizes that value. Monotonicity of implication in its second argument,~\eqref{eq:w-grade} and the grade inequality for~$h$ give the claimed bound. The defining equation makes~$F$ a homomorphism, and induction gives uniqueness.

\smallskip\noindent\emph{Indexed initiality.}
For an object~$I$ let~$D:\E\to\E/I$ be pullback along~$I\to\one$, with right adjoint~$R=\Pi_{I\to\one}$. Write~$P_I$ for the polynomial of the reindexed map. Base change for dependent products gives a natural isomorphism~$\alpha:DP_f\cong P_I D$. For an algebra~$b:P_I V\to V$ in the slice, define~$\bar b:P_f RV\to RV$ by transposing
\begin{equation*}
 DP_f RV \xrightarrow{\alpha_{RV}} P_I DRV
      \xrightarrow{P_I\epsilon_V} P_I V \xrightarrow{b} V\,,
\end{equation*}
where~$\epsilon$ is the counit. By naturality of~$\alpha$, a map~$u:DW_f\to V$ and its transpose~$\bar u:W_f\to RV$ satisfy
\begin{equation*}
 u\circ D\Sup=b\circ P_I(u)\circ\alpha_{W_f}
 \quad\Longleftrightarrow\quad
 \bar u\circ\Sup=\bar b\circ P_f(\bar u)\,.
\end{equation*}
There is exactly one such~$\bar u$, so the reindexed algebra is initial.

\smallskip\noindent\emph{Smallness.}
Suppose~$A$ is modest. If two trees share~$\pair{n,e}$, their root labels agree because~$n$ realizes both. For each~$x$ in the common fibre, a realizer~$m$ of~$x$ gives a common realizer~$\ap e m$ of the corresponding subtrees. Induction on the first tree, with the second arbitrary, gives equality. Thus~$W_f$ is modest.
\end{proof}

The natural numbers object~$N$ has underlying set~$\N$, realizer sets~$\rho_N(n)=\{n\}$ and constant grade~$\tau$. Starting with a realizer of the initial value and iterating a tracker for the step gives a tracker for the recursion arrow. Its grade condition follows by induction. In particular,~$N$ is small.

\section{A small quotient of the two-element object}\label{sec:quotient}

We first bound the number of global elements of a small object in the completion. We then construct a small object~$Q$ and compute all maps~$JX\to Q$ in terms of the grades of~$X$.

\subsection{Global elements of small objects}

Since all monomorphisms are small, every equivalence relation in~$\E$ is bounded. Thus~$\F$ is the full exact completion of the regular category~$\E$. We use the following properties of~$J$ from~\cite[Theorem~5.2, Remark~5.10 and Corollary~5.13]{I}. It is fully faithful, preserves finite limits and finite sums, preserves and reflects covers, and induces bijections on subobjects. Every object of~$\F$ admits a cover by some~$JX$. A map~$g:Y\to B$ belongs to~$\Tcl$ precisely when, for some~$f:X\to A$ in~$\Scl$, there is a commutative square
\begin{equation}\label{eq:covered}
 \begin{tikzcd}[column sep=large,row sep=large]
  JX \arrow[d,"Jf"'] \arrow[r] & Y \arrow[d,"g"] \\
  JA \arrow[r,two heads] & B
 \end{tikzcd}
\end{equation}
in which the bottom arrow and the comparison~$JX\to JA\times_B Y$ are covers. In particular, every monomorphism in~$\F$ is small. Pulling it back along a cover~$JA\cov B$ gives the image under~$J$ of a subobject of~$A$, and the comparison is then an isomorphism.

Propositions~\ref{prop:pi}--\ref{prop:trees} give a representable class of small maps satisfying~$\PE$ and~$\WE$. By~\cite[Proposition~6.10 and Theorem~6.18]{I}, both existence axioms hold in~$\F$. Moreover,~$J$ preserves the W-types of small maps in~$\E$ and carries~$N$ to the natural numbers object of~$\F$ by the proof of~\cite[Theorem~6.18 and Proposition~6.21]{I}. We identify~$J\one$ with~$\one$ and write~$\Gamma Z=\Hom_{\F}(\one,Z)$.

\begin{lemma}\label{lem:small}
The terminal object of~$\F$ is projective with respect to covers. Every small object~$Z$ of~$\F$ admits a cover~$JS\cov Z$ with~$S$ small in~$\E$. Consequently,~$|\Gamma Z|\leq\aleph_0$ for every small~$Z$.
\end{lemma}

\begin{proof}
A cover of~$\one$ in~$\E$ has nonempty domain by~\eqref{eq:lift}. The grades in the domain have join~$\tau$ by~\eqref{eq:join}, so \textup{(G2)} gives an element of grade~$\tau$. Any realizer of this element gives a section. For a cover of~$\one$ in~$\F$, first cover its domain by an object in the image of~$J$. The composite comes from a cover in~$\E$ by fullness and reflection of covers, so it splits. This splits the original cover. Pulling an arbitrary cover back along a global element now gives projectivity.

Apply~\eqref{eq:covered} to~$Z\to\one$. A section of~$JA\cov\one$ comes from an arrow~$a:\one\to A$. Pulling the comparison cover back along~$Ja$ gives~$JS\cov Z$, where~$S=a^*X$ is small by (A1). Projectivity gives a surjection~$\Gamma(JS)\to\Gamma Z$. By full faithfulness,~$\Gamma(JS)$ identifies with the elements of~$S$ of grade~$\tau$, and~$|S|$ is at most countable by modesty.
\end{proof}

\subsection{Maps to the quotient}

Put~$\two=\one+\one$, with tags~$0$ and~$1$. Let~$R\sub\two\times\two$ contain all four underlying pairs with their inherited pair realizers, and assign grades
\begin{equation}\label{eq:R}
 \sz_R(i,j)=
 \begin{cases}
  \tau & \text{if }i=j\,,\\
  d & \text{if }i\ne j\,.
 \end{cases}
\end{equation}
The diagonal and the swap of factors give reflexivity and symmetry. Transitivity follows from the computable projections to the outer tags and the inequality~$\sz_R(i,j)\wedge\sz_R(j,k)\leq\sz_R(i,k)$. Take the effective quotient in~$\F$,
\begin{equation*}
 q:J\two\cov Q,\qquad J\two\times_Q J\two\cong JR
       \quad\text{over }J(\two\times\two)\,.
\end{equation*}
Since~$J\two$ is small,~$Q$ is small by (A6). The equalizer of the two global elements~$q(0),q(1)$ is the image under~$J$ of the singleton of grade~$d$, by pulling back~$JR$ along the pair of tags.

If~$d\ne\tau$, this singleton has no global element, so~$q(0)\ne q(1)$. In particular,~$Q$ is not isomorphic to any~$JY$. Indeed, such an isomorphism would turn~$q$ into~$Jp$ for an arrow~$p:\two\to Y$ coequalizing the projections of~$R$. Since~$(0,1)$ belongs to~$|R|$, equality of the underlying functions would force~$p(0)=p(1)$.

To map an element of grade~$r$ into~$Q$, one can assign the two tags to complementary parts of~$r$. Write
\begin{equation*}
 \Dec(r)=\{(u_0,u_1)\in L^2:u_0\vee u_1=r,\ u_0\wedge u_1=d\}\,.
\end{equation*}

\begin{theorem}\label{thm:formula}
For every~$X$ in~$\E$ there is a bijection
\begin{equation}\label{eq:formula}
 \Hom_{\F}(JX,Q)\cong
   \prod_{x\in |X|}\Dec\bigl(\sz_X(x)\bigr)\,.
\end{equation}
Under precomposition by~$Jf:JY\to JX$, the component~$u_i$ is sent to~$y\mapsto\sz_Y(y)\wedge u_i(fy)$ for~$i=0,1$.
\end{theorem}

\begin{proof}
Given a family~$u=(u_0,u_1)$ on the right, let~$T_u$ have the underlying set and realizers of~$X\times\two$, with the grade of~$(x,i)$ changed to~$u_i(x)$. Both projections~$p_u:T_u\to X$ and~$b_u:T_u\to\two$ are arrows. The first is a cover. A program lifts a realizer by pairing it with a fixed realizer of tag~$0$, and the join condition holds by definition. On~$T_u\times_X T_u$ the two tags give a map into~$R$, since the grades for unequal tags have meet~$d$. Thus~$qJb_u$ coequalizes the kernel pair of~$Jp_u$ and descends uniquely to~$h_u:JX\to Q$.

Suppose~$h_u=h_v$. On~$J(T_u\times_X T_v)$ the pair of tag maps factors through~$JR$ by effectiveness. Full faithfulness gives the corresponding factorization through~$R$ in~$\E$. It follows that~$u_i(x)\wedge v_{1-i}(x)=d$. Distributivity gives
\begin{equation*}
 u_i(x)=u_i(x)\wedge\bigl(v_0(x)\vee v_1(x)\bigr)
       =u_i(x)\wedge v_i(x)\,.
\end{equation*}
Interchanging~$u$ and~$v$ proves equality.

Conversely, let~$h:JX\to Q$. Pull back~$q$ along~$h$ and cover the pullback by some~$JY$. This gives arrows~$p:Y\cov X$ and~$b:Y\to\two$ with~$hJp=qJb$. The two tags on~$Y\times_X Y$ factor jointly through~$R$ as above. Put
\begin{equation*}
 u_i(x)=\bigvee_{\substack{py=x\\ b(y)=i}}\sz_Y(y)\,,
 \qquad \bigvee\varnothing=d\,.
\end{equation*}
Their join is~$\sz_X(x)$ by~\eqref{eq:join}. Their meet is~$d$, since distributivity expands it as a join of meets for unequal tags. The pair~$(p,b)$ gives an arrow~$Y\to T_u$, as the grade of each~$y$ is bounded by the corresponding join. Thus~$h$ and~$h_u$ agree after the cover~$Jp$, proving surjectivity. Pulling~$p_u$ back along~$f$ replaces the grade at~$(f(y),i)$ by its meet with~$\sz_Y(y)$, giving the stated naturality.
\end{proof}

\section{Failure of the two smallness axioms}\label{sec:failure}

\subsection{The two counterexamples}

The same family of maps into~$Q$ detects both failures. In a dependent product these maps appear as global elements. In a W-type they label the leaves immediately below a single root.

\begin{lemma}\label{lem:one}
Let~$V$ be small in~$\F$. If~$\Hom_{\F}(V,Q)$ is uncountable, then~$\PSm$ fails along the terminal map~$V\to\one$, and~$\WS$ fails for the composite~$f:V\to\one\sub\one+Q$ through the first summand.
\end{lemma}

\begin{proof}
The projection~$V\times Q\to V$ is small by pullback. Regard it as an arrow to the terminal object of~$\F/V$. Its dependent product along~$V\to\one$ is~$Q^V\to\one$. Since~$\Gamma(Q^V)\cong\Hom_{\F}(V,Q)$, Lemma~\ref{lem:small} rules out smallness.

The first coproduct inclusion is small by (M). Thus~$f$ is small by composition, and~$\one+Q$ is small by sums and composition with the fold~$\one+\one\to\one$. Disjoint stable sums give~$P_f(Z)\cong Z^V+Q$. The W-type exists by~$\WE$, and Lambek's lemma gives an isomorphism
\begin{equation*}
 [\mathsf{node},\mathsf{leaf}]: W_f^V+Q\xrightarrow{\ \sim\ }W_f\,.
\end{equation*}
Both components are monic. Exponentiation by~$V$ is a right adjoint and preserves monomorphisms, so the composite
\begin{equation}\label{eq:height}
 Q^V\xrightarrow{\ \mathsf{leaf}^V\ }W_f^V
     \xrightarrow{\ \mathsf{node}\ }W_f
\end{equation}
is monic. Thus applying~$\mathsf{node}$ once to~$V$-indexed families of leaves gives uncountably many global elements of~$W_f$. By Lemma~\ref{lem:small},~$W_f$ is not small.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose~$d\ne\tau$. By \textup{(G2)}, one entry of each decomposition of~$\tau$ must be~$\tau$, forcing the other to be~$d$. Thus~$\Dec(\tau)=\{(\tau,d),(d,\tau)\}$. Every natural number has grade~$\tau$, so Theorem~\ref{thm:formula} gives
\begin{equation*}
 \Gamma(Q^{JN})\cong\Hom_{\F}(JN,Q)
    \cong\{0,1\}^{\N}\cong\mathcal P(\N)\,.
\end{equation*}
Apply Lemma~\ref{lem:one} with~$V=JN$. In particular, the two-element chain suffices.

For the subterminal example, take~$L=\mathcal P(\N)\cup\{\tau\}$, where~$\tau$ is a new top strictly above~$k=\N$ and~$d=\varnothing$. A family containing~$\tau$ has join~$\tau$, and all other joins are unions. This gives the frame distributivity law and \textup{(G2)}. For a nonempty family of subsets, choose one member witnessing each integer in the union, or one arbitrary member if the union is empty. This proves \textup{(G1)}.

Let~$K$ be a singleton of grade~$k$ with realizer~$0$. Its map to~$\one$ is monic and small, although~$K$ has no global elements since~$k<\tau$. Theorem~\ref{thm:formula} now gives
\begin{equation*}
 \Hom_{\F}(JK,Q)\cong\Dec(k)
    =\{(C,\N\setminus C):C\subseteq\N\}\,.
\end{equation*}
Apply Lemma~\ref{lem:one} with~$V=JK$. Here even the signature~$JK\to\one+Q$ is monic.
\end{proof}

\subsection{Binary sequences in marked assemblies}\label{sec:bits}

In the two-element case, we can describe the map associated to~$C\subseteq\N$ explicitly. Write~$\chi_C$ for the characteristic function of~$C$. Take~$T_C$ with the underlying assembly of~$N\times\two$ and mark just the graph
\begin{equation*}
 (T_C)_*=\{(n,\chi_C(n)):n\in\N\}\,.
\end{equation*}
The projection~$p_C:T_C\to N$ is onto on marked elements, and the constant bit~$0$ suffices to lift realizers. Thus~$p_C$ is a cover even if~$\chi_C$ is not recursive. The second projection followed by~$q$ in the completion descends to~$h_C:JN\to Q$. For~$C\ne D$ choose~$n$ at which the bits differ. The two marked elements over~$n$ give a marked element of~$T_C\times_N T_D$ with unequal tags. By~\eqref{eq:R} this precludes~$h_C=h_D$.

An arrow~$N\to\two$ in~$\E$ must compute its bit from~$n$, and every recursive bit function defines such an arrow. By full faithfulness and the exponential adjunction, the comparison
\begin{equation*}
 J(\two^N)\longrightarrow Q^{JN}
\end{equation*}
obtained by transposing evaluation followed by~$q$ has precisely the recursive sequences in its image on global elements. Since~$\one$ is projective, this comparison cannot be a cover.

\begin{corollary}\label{cor:finite}
For the two-element chain and any small object~$V$ in~$\F$, the object~$Q^V$ is small if and only if~$\Gamma V$ is finite. In particular, for~$X$ small in~$\E$, the object~$Q^{JX}$ is small if and only if~$X_*$ is finite.
\end{corollary}

\begin{proof}
Identify~$\Gamma Q$ with~$\{0,1\}$ by the two tags. For every object~$T$ of~$\F$, the function
\begin{equation}\label{eq:bits}
 \Hom_{\F}(T,Q)\longrightarrow\Set(\Gamma T,\{0,1\}),\qquad
 h\longmapsto\Gamma h
\end{equation}
is bijective. For~$T=JX$, this follows from~\eqref{eq:formula} and its naturality on global elements, since~$\Dec(d)$ is a singleton and~$\Gamma(JX)=X_*$. In general, take a cover~$JX\cov T$. Its kernel pair is a subobject of~$J(X\times X)$ and hence is isomorphic to some~$JY$. Maps~$T\to Q$ correspond to maps~$JX\to Q$ agreeing on the two projections from~$JY$. The functor~$\Gamma$ preserves kernel pairs and sends the cover to a surjection by Lemma~\ref{lem:small}. Thus the same compatibility condition characterizes functions~$\Gamma T\to\{0,1\}$, proving~\eqref{eq:bits}.

If~$\Gamma V$ is infinite,~\eqref{eq:bits} gives uncountably many global elements of~$Q^V$. If~$\Gamma V$ has~$m$ elements, order them and evaluate at these points to obtain~$Q^V\to Q^m$, where~$Q^m$ denotes a finite product. On maps from any~$T$, the resulting function identifies by~\eqref{eq:bits} with the bijection
\begin{equation*}
 \Set(\Gamma T\times\Gamma V,\{0,1\})
    \cong\Set(\Gamma T,\{0,1\})^m\,.
\end{equation*}
It follows that~$Q^V\cong Q^m$. Finite products of small objects are small by pullback and composition, including the empty product.
\end{proof}

\section{Collection and multiple choice}\label{sec:amc}

Collection provides a small refinement for each given cover. The weak axiom of multiple choice~$\AMC$ requires a small family of refinements that works for all covers, locally on the base. We recall its precise form from~\cite[Definition~3.1 and the axiom on p.~9]{AMC}.

For every small map~$f:X\to A$ there must be a cover~$a:B\cov A$ such that the pullback~$f_B:X_B=B\times_A X\to B$ fits into a collection square with all four sides small. In the diagram
\begin{equation}\label{eq:amc}
 \begin{tikzcd}[column sep=large,row sep=large]
  D \arrow[r,"v",two heads] \arrow[d,"g"'] &
  X_B \arrow[r,two heads] \arrow[d,"f_B"] &
  X \arrow[d,"f"]\\
  C \arrow[r,"p"',two heads] &
  B \arrow[r,"a"',two heads] & A
 \end{tikzcd}
\end{equation}
the right square is a pullback and the left square is the collection square. The preliminary cover~$a$ need not be small. The left square must be covering, so~$p$ and~$(g,v):D\to C\times_B X_B$ are covers. In addition, for every~$l:W\to B$ and every cover~$e:Y\cov W\times_B X_B$, there must be a cover~$r:W'\cov W$, an arrow~$c:W'\to C$ with~$pc=lr$, and an arrow
\begin{equation*}
 t:W'\times_C D\longrightarrow Y
 \qquad\text{with}\qquad
 et=(r\operatorname{pr}_1,v\operatorname{pr}_2)\,.
\end{equation*}

\begin{theorem}\label{thm:iff}
For every frame~$L$ satisfying \textup{(G1)} and \textup{(G2)}, we have
\begin{equation*}
 |L|=1\quad\Longleftrightarrow\quad \AMC_{\E_L}
 \quad\Longleftrightarrow\quad \PSm_{\F_L}
 \quad\Longleftrightarrow\quad \WS_{\F_L}\,.
\end{equation*}
\end{theorem}

\begin{proof}
Suppose~$L$ has one element. For a small map~$f:X\to A$, take~$B=C=A$ and~$a=p=\id_A$ in~\eqref{eq:amc}. Take~$f$ itself as its pullback along the identity, so~$X_B=X$. Put
\begin{equation*}
 |D|=\{(x,n):n\rz_X x\},\qquad
 \rho_D(x,n)=\{n\},\qquad v(x,n)=x\,.
\end{equation*}
The map~$v$ is a cover by the identity lifting program. Both~$v$ and~$g=fv$ are small, since a common realizer fixes~$n$ and, over a fixed point of~$A$, also fixes~$x$ by modesty of the fibre of~$f$.

Given~$l:W\to A$ and a cover~$e:Y\cov W\times_A X$, take~$W'$ with elements~$(w,m)$ for~$m\rz_W w$ and sole realizer~$m$ at~$(w,m)$. Projection gives a cover~$r:W'\cov W$, and we put~$c=lr$. Choose a lifting program~$u$ for~$e$. For each~$((w,m),(x,n))\in W'\times_A D$ choose a point of~$Y$ over~$(w,x)$ realized by~$\ap u{\pair{m,n}}$. These choices define the required arrow~$t$, since~$\pair{m,n}$ is the sole realizer of this input and~$u$ tracks all the choices. This proves~$\AMC$ in~$\E_L$.

If~$\E_L$ satisfies~$\AMC$, the two smallness axioms established in Sections~\ref{sec:assemblies} and~\ref{sec:small} pass to~$\F_L$ by~\cite[Theorems~3.9 and~3.10]{AMC}. Conversely, for every nontrivial~$L$, the argument with~$JN$ in the proof of Theorem~\ref{thm:main} shows that both axioms fail in~$\F_L$.
\end{proof}

\paragraph{A direct obstruction to multiple choice.}
For~$d\ne\tau$, the covers of Section~\ref{sec:bits} also show directly why~$\AMC$ fails. For each~$H\subseteq\N$, assign grade~$\tau$ to the graph of~$\chi_H$ in~$N\times\two$ and grade~$d$ elsewhere. As before, this gives a cover~$p_H:T_H\cov N$.

Suppose~\eqref{eq:amc} exists for~$N\to\one$. By the splitting argument of Lemma~\ref{lem:small}, choose~$b:\one\to B$. The fibre~$C_b$ of~$p$ is small and has at most countably many global elements. For each such element~$i$, pulling back the comparison cover gives a cover~$v_i:D_i\cov N$. Now apply the collection property with~$W=\one$,~$l=b$ and~$e=p_H$, using~$\one\times_B X_B\cong N$. A section of~$W'\cov\one$ selects an index~$i$ and a factorization of~$v_i$ through~$p_H$.

For a fixed~$i$, there are at most countably many arrows~$D_i\to\two$, since each tracker determines at most one function into a modest object. For every~$n$, some element over~$n$ in~$D_i$ has grade~$\tau$ by~\eqref{eq:join} and \textup{(G2)}. At such an element, the bit component of any factorization through~$p_H$ must equal~$\chi_H(n)$. Each pair consisting of an index and a bit map thus accounts for at most one~$H$. The countably many pairs cannot account for all of~$\mathcal P(\N)$.

\paragraph{Size of the examples.}
Both counterexamples admit essentially small versions. Restrict the source to the full subcategory on objects of cardinality at most~$\mathfrak c=2^{\aleph_0}$. Finite limits, finite sums, subobjects and images stay in the subcategory, so the cover criterion and the Heyting operations on subobjects are unchanged. The generic family fits this bound since each disjoint family of nonempty subsets of~$\N$ is countable and~$|L|\leq\mathfrak c$ in both examples. The lists used for Collection also fit.

For a small map~$f$, the fibres are countable. Each set of sections therefore has cardinality at most~$\mathfrak c^{\aleph_0}=\mathfrak c$. Each tree has at most countably many nodes, since each finite level is countable, and can be coded by a countable set of labelled finite addresses. Thus dependent products and W-types for small maps restrict to this full subcategory, with their indexed universal properties. Passing to a small skeleton gives the same examples up to equivalence.

Theorem~\ref{thm:iff} characterizes preservation within this family of graded assemblies. In both counterexamples the embedding~\eqref{eq:height} uses the new quotient~$Q$ in the codomain of the signature~$f:V\to\one+Q$. Thus the failure of~$\WS$ is compatible with preservation by~$J$ of the W-types of the original small maps.

\end{document}